\documentclass[11pt]{article}
\usepackage[margin=1.04in]{geometry}
\usepackage[T1]{fontenc}\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Energy conservation and irreversible gates in local Ising circuits},pdfauthor={Mark Gladden - Astra 6.2}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\DeclareMathOperator{\tr}{Tr}\DeclareMathOperator{\Ad}{Ad}
\newcommand{\one}{\mathbf 1}\newcommand{\ii}{\mathrm i}
\newcommand{\op}{\mathrm{op}}
\title{Energy conservation and irreversible gates in local Ising circuits}
\author{Mark Gladden - Astra 6.2\\{\small EQP.ai research laboratory}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Which local noise processes can a circuit hide while conserving energy at its output? For an Ising ring with nonzero transverse fields and bond couplings, we show that a circuit preserving the first two energy moments on every input has only unitary gates whenever each gate's backward cone leaves two consecutive sites outside it. Conservation of the mean alone suffices if the completed channel is unital. Under the same cone bound and exact mean conservation, the first irreversible gate forces a variance increase on some input. A lower bound is set by a local commutator singular value, the gate's Kraus rank, and its Kraus Gram defect. For two staggered nearest-neighbor layers on an even ring of at least eight sites, we classify the remaining unitary actions: a single nonzero longitudinal field forces the identity, while removing all longitudinal fields also allows global spin flip. For the uniform mixed-field chain we separately treat mean-preserving disjoint block channels, monomial and Clifford symmetries, and the finiteness of fixed-depth conserving circuit actions. These conclusions distinguish local implementation from causality, and do not classify arbitrary-depth non-Clifford unitary symmetries.
\end{abstract}

\section{An energy test for a circuit}
Take a finite ring of qubits. Measuring the energy and forgetting the outcome gives a channel that preserves the \emph{entire} energy distribution and can destroy a coherent superposition of distinct energies. Thus it is not energy conservation alone that might rule out a dissipative implementation. Suppose instead that a shallow circuit, whose gates may each lose quantum information, preserves the first two energy moments for every input state. Can a later gate compensate for the first irreversible gate? On the chains studied here the answer is no, for a reason visible at the boundary of a single gate's past light cone.

Write $X_j,Y_j,Z_j$ for Pauli matrices on site $j\in\mathbb Z/N\mathbb Z$. Our Hamiltonian is
\begin{equation}
 H=\sum_j\big(J_jZ_jZ_{j+1}+g_jX_j+h_jZ_j\big),
 \qquad J_j g_j\ne0\quad\text{for every }j .
 \label{eq:H}
\end{equation}
All couplings are real. We specify separately when the chain is uniform, writing $J,g,h$ for its couplings. A local gate is a completely positive, trace-preserving (CPTP) map from an interval of qubits to the \emph{same} qubits. Each layer is a tensor product of disjoint gates; their composition is $\Phi$, with Heisenberg adjoint $T=\Phi^\dagger$. Local, freshly introduced and discarded environments are allowed, but there are no additional wires retained between gates, correlated environments, shared random variables, or nonlocal control. The model restricts the factorization of the channel, not just the radius of its action on observables. Neither conservation nor unitality is imposed gate by gate.

Our main conclusion (\S\ref{sec:noise}) is a factor-by-factor obstruction. As soon as the relevant backward cones are contained in intervals that leave two consecutive sites outside, endpoint conservation of $H$ and $H^2$ implies that every factor is unitary. Section~\ref{sec:variance} gives a defect estimate when an irreversible gate follows an exactly unitary prefix. Section~\ref{sec:two} resolves the unitary problem for two staggered layers with arbitrary gates, including spatial disorder. The final sections isolate what is known when the second moment, the depth-two architecture, or the gate restrictions are changed.

The Kraus commutant criterion for a channel preserving an energy distribution is established \cite[Lemma~1 and Eq.~(13)]{cy}. C\^{\i}rstoiu, Korzekwa and Jennings study quantitative relations between symmetry, conservation and the unitarity of an entire channel \cite{ckj}. Our bound instead detects one noisy gate within a prescribed factorization. A close predecessor is the work of \v{Z}nidari\v{c}, Benenti and Casati on local, translation-invariant Lindblad equations. Their Theorem~VII.4 rules out two-site translationally repeated dissipators that preserve the mean of the uniform Ising interaction with a transverse field \cite{zbc}. Here the finite circuit can vary from site to site. Its intermediate gates need not preserve the mean, and its endpoint need not be the exponential of a local conserving generator. Conversely, our multilayer obstruction uses a second moment unless the whole channel is unital. Multiplicative domains \cite{cjk}, quantum error correction \cite{kl}, the local-charge theorem of Chiba \cite{chiba}, and the index of a one-dimensional locality-preserving unitary \cite{gnvw} enter different parts of the argument; we indicate precisely where.

\section{The local obstruction}\label{sec:noise}
For an interval $S$, $\mathcal A_S$ denotes all matrices on $S$ tensored with the identity elsewhere. By the backward cone of a gate we mean the support enclosure obtained by growing its interval through earlier layers whenever a gate intersects the current enclosure.

\begin{lemma}[Scalar compact commutant]\label{lm:comm}
If $Q\in\mathcal A_{[a,b]}$ commutes with \eqref{eq:H} and two consecutive sites lie in the complement of $[a,b]$, then $Q$ is scalar.
\end{lemma}
\begin{proof}
Project $[H,Q]$ onto terms carrying $Z$ at the exterior site $a-1$. The opposite exterior site is distinct, so the only surviving term is $J_{a-1}Z_{a-1}[Z_a,Q]$. Therefore $[Z_a,Q]=0$. The Jacobi identity and $[H,Z_a]=-2\ii g_aY_a$ now imply $[Y_a,Q]=0$. The commutant of $Z_a$ and $Y_a$ acts trivially on $a$. Remove that site and iterate.
\end{proof}
The statement is about one compact operator, not a sum of translated densities. It also applies at $h_j=0$. One omitted site would not suffice in general: a reflection fixing that site on a uniform ring commutes with $H$ and need not be scalar.

For a whole-system Kraus representation $\Phi(\rho)=\sum_a K_a\rho K_a^\dagger$, define $\Delta_k=T(H^k)-H^k$. Expanding and using $\sum_aK_a^\dagger K_a=\one$ gives
\begin{equation}
 C_H(\Phi):=\sum_a[H,K_a]^\dagger[H,K_a]
       =\Delta_2-\Delta_1H-H\Delta_1\ \ge 0 .
 \label{eq:defect}
\end{equation}
Thus $\Delta_1=\Delta_2=0$ forces $[H,K_a]=0$ for each $a$ in any representation. Conversely these commutations make $T$ fix every spectral function of $H$. If $\Phi$ itself is unital, $T$ is trace preserving in addition to being unital and completely positive (UCP). When $T(H)=H$, the Schwarz inequality then gives $T(H^2)-H^2\ge0$ with zero trace, so the second moment follows automatically.

\begin{theorem}[Irreversibility cannot be hidden]\label{th:noise}
Assume every gate's backward cone lies in an interval leaving two consecutive sites outside it. If $T(H)=H$ and $T(H^2)=H^2$, every constituent gate of $\Phi$ is a unitary channel. The same holds if $\Phi$ is unital and $T(H)=H$.
\end{theorem}
\begin{proof}
Process gates in time order. Let $W$ be the product of the preceding gates, already proved unitary (initially the identity). If $A_i$ are the local Kraus operators of the next gate and $L_a$ are those of the entire remaining tail, then $K_{ai}=L_a A_i W$ are Kraus operators for $\Phi$. By \eqref{eq:defect} they all commute with $H$, and so do their adjoints. Trace preservation of the tail gives
\begin{equation}
 Q_{ij}=\sum_a K_{ai}^\dagger K_{aj}
       = W^\dagger A_i^\dagger A_j W .
 \label{eq:pull}
\end{equation}
This operator both commutes with $H$ and lies in the backward cone. Lemma~\ref{lm:comm} gives $A_i^\dagger A_j=c_{ij}\one$. This is the full-input-space form of the Knill--Laflamme condition \cite{kl}. Indeed, diagonalize the positive Gram matrix $(c_{ij})$ by a Kraus rotation. Every surviving operator then satisfies $A_i^\dagger A_i=\lambda_i\one$ with $\lambda_i>0$; it is invertible since its input and output dimensions agree. Two such operators cannot have vanishing cross product $A_i^\dagger A_j$. Exactly one survives and trace preservation makes it unitary. This closes the induction. The argument preceding the theorem proves the unital alternative.
\end{proof}
Only Lemma~\ref{lm:comm} is Hamiltonian specific. In the same architecture the theorem applies whenever the commutant in each relevant cone algebra consists of scalars. If each gate spans at most $b$ sites, a sufficient size bound for $D$ layers is
\begin{equation}
 b+2(D-1)(b-1)\le N-2,
 \label{eq:range}
\end{equation}
since each preceding layer adds at most $b-1$ sites at either end and disjoint gates in the same layer do not enlarge the original support. For nearest neighbors a nonunitary implementation obeying either endpoint condition must have $D>(N-2)/2$: in particular $D\ge N/2$ for even $N$. This is a lower bound, not a construction at that depth.

Figure~\ref{fig:cone} illustrates the two exterior sites in the nearest-neighbor case.

\begin{figure}[htbp]
\centering\includegraphics[width=.91\linewidth]{figures/backward_cone.pdf}
\caption{Backward cone of a two-site gate $E$ in three nearest-neighbor layers. Only the gates reached from $E$ are shown. The ring is cut between sites 7 and 0: these two sites, marked by dashed wires at opposite ends, are consecutive on the ring and lie outside the cone.}
\label{fig:cone}
\end{figure}

A distinction from strict causality can already be seen for the uniform chain. Let $S$ translate by one site. The nonunitary mixture $(\Ad_S+\Ad_{S^{-1}})/2$ preserves every spectral function of $H$ but has causal radius one. For $N\ge3$ its adjoint sends $X_0$ to $(X_{-1}+X_1)/2$, reducing its normalized Hilbert--Schmidt norm to $1/\sqrt2$. This is compatible with the known distinction between causal and locally implementable channels \cite{pc}. The two branches are not independent choices at each site.

\section{A commutator bound and its variance interpretation}\label{sec:variance}
Write $\|O\|_2^2=\tr(O^\dagger O)/d$ for the normalized Hilbert--Schmidt norm squared in dimension $d$. For an interval $S$ of length $L\le N-2$ define
\[
 \sigma(S)=\min\{\|[H,Q]\|_2:Q\in\mathcal A_{S},\
                      \tr Q=0,\ \|Q\|_2=1\}.
\]
The minimum over complex operators is positive by Lemma~\ref{lm:comm} and compactness. For uniform couplings we write $\sigma_L=\sigma(S)$. Only $S$ and its two distinct exterior sites participate, so this number depends on neither the position nor $N$ in the stated range. With disorder one must use the couplings of the actual interval and its boundary bonds. No size-independent lower bound in $L$ is asserted.

For a gate $E$ on a $d$-dimensional space with $r$ Kraus operators define
\begin{align}
 \Gamma(E)^2
 &=\sum_{i,j}\left\|A_i^\dagger A_j
       -d^{-1}\tr(A_i^\dagger A_j)\one\right\|_2^2 \notag\\
 &=d^{-1}\tr(E(\one)^2)-\tr(\omega_E^2),
 \label{eq:gamma}
\end{align}
where $\omega_E$ is the normalized Choi state. In the first sum the uncentered squared norms sum to $d^{-1}\tr[(\sum_iA_iA_i^\dagger)^2]$ by cyclicity; the subtracted squared scalar parts sum to $d^{-2}\sum_{ij}|\tr(A_i^\dagger A_j)|^2$, the Choi purity by vectorizing the Kraus operators. Thus the defect is representation independent and vanishes exactly for a unitary gate by the Gram argument.

\begin{theorem}\label{th:quant}
Suppose $E$ follows an exactly unitary prefix $W$, its backward cone lies in an interval $S$ of length $L\le N-2$, and it is followed by an arbitrary CPTP tail. Then
\begin{equation}
 \|C_H(\Phi)\|_{\op}\ \ge\
          \frac{\sigma(S)^2}{4r^2}\Gamma(E)^2 .
 \label{eq:quant}
\end{equation}
This bound does not assume mean conservation. One may take $r$ to be the minimal Kraus rank.
\end{theorem}
\begin{proof}
In \eqref{eq:pull} put $R_{ai}=[H,K_{ai}]$ and $\eta=\|C_H(\Phi)\|_{\op}$. Without any conservation assumption,
\[
 [H,Q_{ij}]=\sum_a(-R_{ai}^\dagger K_{aj}+K_{ai}^\dagger R_{aj}).
\]
For each $i$ the column operators with entries $R_{ai}$ and $K_{ai}$ have norms at most $\sqrt\eta$ and $1$, respectively, because their squared norms are bounded by \eqref{eq:defect} and by $W^\dagger A_i^\dagger A_i W\le\one$. Hence $\|[H,Q_{ij}]\|_{\op}\le2\sqrt{\eta}$. Centering $Q_{ij}$ does not change its commutator. Conjugation by $W$ and extension by identities preserve normalized Hilbert--Schmidt norms. Thus each centered summand in \eqref{eq:gamma}, times $\sigma(S)^2$, is at most $\|[H,Q_{ij}]\|_2^2\le4\eta$. Sum over $r^2$ pairs.
\end{proof}
If $\epsilon_k=\|\Delta_k\|_{\op}$, then $\epsilon_2+2\|H\|_{\op}\epsilon_1$ also bounds the right side of \eqref{eq:quant} from above. Under exact mean conservation the change of energy variance on state $\rho$ is $\tr(\rho C_H)$. It is nonnegative for all states, and its maximum obeys \eqref{eq:quant}; the positive lower bound for a noisy gate need not hold on every state. The estimate presupposes an exactly unitary prefix, not an approximately reversible one.

\section{The unitary ambiguity in two staggered layers}\label{sec:two}
Even when noise has been excluded, a conserving unitary could still act nontrivially. There is a complete answer for two alternating matchings of two-site gates. No gates are required to coincide.

\begin{theorem}\label{th:2}
Let $N\ge8$ be even. Let $A$ be a product of unitaries on the bonds $(2j,2j+1)$ and $B$ a product on $(2j-1,2j)$. If $U=BA$ commutes with \eqref{eq:H}, then, up to an overall phase, $U=\one$ if any $h_j\ne0$. If all $h_j=0$, the only possibilities are $\one$ and $\prod_jX_j$, and both occur. The same classification of \emph{completed actions} holds for two layers of CPTP gates that satisfy either endpoint hypothesis of Theorem~\ref{th:noise}.
\end{theorem}
\begin{proof}
Put $C=B^\dagger$. The two tilings give identical operators
\[
 H'=AHA^\dagger=CHC^\dagger .
\]
For a two-site unitary $V$ write $L_V=V(Z\otimes\one)V^\dagger$ and $R_V=V(\one\otimes Z)V^\dagger$. Call an image proper if it acts only on its original site. In a given tiling, each term of $H'$ is internal to a block except the transformed crossing bonds, which are nonzero real multiples of $R_j\otimes L_{j+1}$ for neighboring blocks $j,j+1$.

The competing four-site spans are shown in Figure~\ref{fig:span}.

\begin{figure}[htbp]
\centering\includegraphics[width=.91\linewidth]{figures/crossing_span.pdf}
\caption{Alternative staggered tilings of the same ring segment, not successive time steps. The dashed bond between 1 and 2 crosses adjacent $A$ blocks; after conjugation, its support can span sites 0 through 3. No transformed term in the $C$ tiling can touch both 0 and 3. The diagram shows support enclosures, not a claim that the boundary component is nonzero.}
\label{fig:span}
\end{figure}

\emph{Longest spans.} Project the Pauli expansion onto strings nonidentity at the two ends of an $A$-crossing span of four sites. Identities on the two middle sites are permitted. No $C$ term covers both endpoints, and no other $A$ term does. The projection of the crossing term is a tensor product of the part of $R_j$ acting nontrivially on its first site and the part of $L_{j+1}$ acting nontrivially on its second site. Since $J_k\ne0$, either $R_j$ or $L_{j+1}$ is proper. The converse tiling yields the identical alternative for its crossing bonds. The size and parity assumptions ensure these opposite spans are distinct around the ring.

In fact at least one boundary image of \emph{each gate} is proper. Suppose an $A$ gate on $[0,1]$ has both images improper. The preceding $R$ is proper on $-1$, and the following $L$ is proper on $2$. Thus the two $A$-crossings contribute nonzero string components with endpoint pairs $(-1,1)$ and $(0,2)$, respectively, and identity outside the corresponding triples. Each such component comes from a unique term in the $A$ tiling. In the $C$ tiling only the crossing between $[-1,0]$ and $[1,2]$ can supply either pair. For this single tensor product its left factor must have a component nontrivial at $-1$ and its right factor one nontrivial at $2$. Their product would give a nonzero component at both $-1,2$, forbidden by the longest-span alternative for $C$. Interchanging $A,C$ proves the claim for all gates.

\emph{The common qubit.} If $L=\ell\otimes\one$ is proper, $\ell$ is a traceless Hermitian involution. Commutation $[L,R]=0$ and the two trace relations $\tr R=\tr(LR)=0$ give $R=\one\otimes u+\ell\otimes v$, with $u,v$ traceless Hermitian. Suppose $v\ne0$ in the $A$ gate on $[0,1]$. Then the next $L=\ell_2$ is onsite, and the crossing gives the nonzero three-site tensor $J_1\,\ell_0\otimes v\otimes\ell_2$. The corresponding $C$ crossing must act at site $2$ through the left image of block $[1,2]$, which is therefore improper. Its right image $r_2$ and the preceding block's right image $r_0$ are both proper, by the two alternatives just proved. Decomposing the left image on $[1,2]$ in $\one,r_2$ gives the matching triple as $J_0\,r_0\otimes v'\otimes r_2$. Equality of these nonzero simple tensors and normalization imply $r_0=s\ell_0$ for a sign $s$. In particular the images of the \emph{same physical} $Z_0$ under $A,C$ agree up to $s$.

Now commute these images with $H'$. Since $[H,Z_0]=-2\ii g_0Y_0$, $A Y_0 A^\dagger=s C Y_0 C^\dagger$. These two operators are supported on $[0,1]$ and $[-1,0]$ respectively, so both are onsite. The images of $Y_0,Z_0$ generate the full qubit algebra on site $0$. Any two-qubit unitary normalizing this one-site algebra is a product: remove its induced inner automorphism on the first qubit and the result lies in that algebra's commutant. This contradicts $v\ne0$. Reflection and exchange of the two tilings rule out every other one-sided failure. All boundary images are now proper.

\emph{The remaining phase.} Compose a gate with output rotations sending its two boundary images back to the original $Z$ axes. It then commutes with both onsite $Z$'s, hence is diagonal, with a factorization up to phase into onsite $Z$ rotations and $\exp(\ii c Z\otimes Z)$. Consider a bond $[j,j+1]$ internal to an $A$ gate. In the $C$ tiling its two-site interaction coefficient matrix in Pauli coordinates has rank one since it is a crossing of proper images. In the $A$ tiling project onto Pauli strings nonidentity at both $j,j+1$ and identity elsewhere. The whole internal two-site Hamiltonian must be projected, including both transverse fields. Adjacent crossing bonds contribute nothing because their exterior factor is a traceless onsite image. Output rotations act on the matrix by left and right orthogonal transformations and preserve its rank. Writing $z$ for the longitudinal axis and $m_j,m_{j+1}$ for appropriate transverse unit vectors, direct diagonal conjugation gives this bond's matrix as
\[
 J_j zz^{\mathsf T}
 +\sin(2c)\big(g_jm_jz^{\mathsf T}
             +g_{j+1}zm_{j+1}^{\mathsf T}\big).
\]
Indeed conjugating $X\otimes\one$ produces a one-site transverse term and a transverse--$Z$ term of coefficient $\pm\sin(2c)$, and conversely at the other site. In the row basis $(m_j,z)$ and column basis $(m_{j+1},z)$ the indicated submatrix has entries $0,g_j\sin(2c),g_{j+1}\sin(2c),J_j$ in row order. Its determinant is $-g_jg_{j+1}\sin^2(2c)$. Rank one forces $c\in(\pi/2)\mathbb Z$, when the phase is itself a product. Exchange the tilings to conclude the same for $C$.

\emph{Onsite signs.} Write $U=\bigotimes_j w_j$. Matching each bond gives $w_jZw_j^\dagger=s_jZ$ with $s_js_{j+1}=1$. All signs equal $s$. Matching the onsite term fixes $g_jX+h_jZ$ under $w_j$; its inner product with $Z$ gives $sh_j=h_j$. A single longitudinal pin suffices for $s=1$. Each $w_j$ then fixes $X,Z$ and is scalar. For $h_j=0$ throughout, $s=-1$ fixes $X$ and negates $Z$, making $w_j$ a phase times $X$; the stated flip indeed conserves $H$. This concerns the completed action, not the separate onsite rotations in its layers. Bound~\eqref{eq:range} and Theorem~\ref{th:noise} give the channel assertion.
\end{proof}

\section{Mean-energy conservation with no unitality assumption}
The first two moments are not interchangeable in general. For $H=\operatorname{diag}(0,1,2)$, measure in its eigenbasis, keep either extremal state, and send the middle state to an equal mixture of the extremal states. This nonunital channel has $T(H)=H$ and $T(H^2)-H^2=\operatorname{diag}(0,1,0)$. It is a control on the moment hypothesis, not a counterexample on the Ising ring. There is a positive first-moment-only result for a single layer.
\begin{prop}\label{th:block}
Partition the uniform ring, with $Jgh\ne0$, into at least three nonempty contiguous blocks. If the tensor product of arbitrary CPTP block gates preserves the mean energy of every input, the completed channel is the identity.
\end{prop}
\begin{proof}
Write $T_b$ for each UCP block adjoint. Project $T(H)=H$ onto terms traceless on two specified adjacent blocks and identity elsewhere. The rest of the ring is nonempty, and the crossing bond is the unique term meeting both blocks. Equality of nonzero simple tensors gives a centered image $c Z$ for each physical boundary $Z$ in its home block, with the two crossing coefficients multiplying to one. The uncentered image is $a\one+cZ$ with $a,c$ real. UCP contraction gives $|a|+|c|\le1$. Both adjacent coefficients therefore have modulus one, so $a=0$ and the boundary images are signed copies of their physical operators. In particular every crossing bond is fixed. Separating the remaining single-block terms gives $T_b(H_b)=H_b+\kappa_b\one$ for each internal Hamiltonian $H_b$. Order preservation confines the spectrum of $T_b(H_b)$ to the original spectral interval, forcing $\kappa_b=0$ in every block.

At its left boundary let $T_b(Z_1)=sZ_1$. A unitary sent to a unitary by a UCP map belongs to its multiplicative domain \cite{cjk}: it can be moved through the map on either side of any product. Applying this fact to $[H_b,Z_1]$ gives $T_b(Y_1)=sY_1$, hence $T_b(X_1)=X_1$ and all three are in the multiplicative domain. If the block has more than one site,
\[
 [H_b,Y_1]=2\ii(gZ_1-hX_1-JX_1Z_2)
\]
gives $T_b(Z_2)=s Z_2+(s-1)h\one/J$. For $s=-1$ the right side has norm $1+2|h/J|>1$, contradicting UCP contraction. Thus $Z_1,Z_2$ are fixed. At the next site repeat the two commutators, now subtracting the already fixed left-neighbor term $JX_2Z_1$. Induction fixes all single-site matrices in the multiplicative domain, hence their entire matrix algebra. In a singleton block fixing $H_b=gX+hZ$ directly forces $s=1$. Every factor is the identity.
\end{proof}
The neighboring-block projection is special to disjoint gates. The proposition does not settle overlapping nonunital layers that fix only $H$.

\section{Other unitary restrictions on the uniform chain}
We now assume $Jgh\ne0$. Two arguments give a classification within specific classes at unrestricted circuit depth. A separate argument proves discreteness of actions at fixed depth without classifying the isolated ones.

\begin{prop}[Configuration permutations and Clifford actions]
On a ring of $N\ge5$, every conserving unitary monomial in the computational basis is a phase times a dihedral permutation of sites. The same conclusion holds for a conserving Clifford unitary if $|J|,|g|,|h|$ are pairwise distinct. A bounded-displacement such symmetry of the infinite chain (or a compatible all-size rule) can only translate sites; a nonzero translation is not a finite-depth ancillary-wire-free circuit action.
\end{prop}
\begin{proof}
Write a monomial unitary as $U|x\rangle=e^{\ii\theta_x}|f(x)\rangle$. Off-diagonal matrix elements of $H$ are $g$ on hypercube edges and zero elsewhere. Thus $f$ preserves adjacency and equalizes phases along every edge. Connectivity makes the phase constant. After translating $f(0)$ to zero, the neighbors of zero are permuted. Distances to zero and its $N$ neighbors determine a vertex (they give its weight and the membership of each coordinate in its support), so $f(x)=b\oplus\pi(x)$ for a coordinate permutation $\pi$. In the diagonal energy, expand in the distinct Boolean monomials $z_j=(-1)^{x_j}$ and $z_jz_{j+1}$. Equality of the linear coefficients $h\ne0$ forces every bit-flip sign to be positive. The quadratic coefficients $J\ne0$ then require $\pi$ to preserve the undirected cycle. The dihedral site permutations so obtained do conserve $H$.

For a Clifford, conjugation acts injectively on Pauli strings up to sign. The distinct coefficient magnitudes force $X$ terms, $Z$ terms and bond terms separately to be permuted without signs. Preservation of commutation tells us that the $X$ and $Z$ permutations are identical; bond preservation again gives a cycle automorphism. This specifies the action on the full algebra. Finally reflection on an infinite chain does not have bounded displacement. A translation has qubit-chain index $2^k$ for shift $k$ with a choice of orientation, whereas finite-depth circuits have index one \cite{gnvw}. The index statement is not a prohibition against implementing a finite-ring shift with a depth growing with ring length.
\end{proof}

\begin{prop}[Finitely many physical actions at fixed depth]\label{pr:finite}
For a fixed nearest-neighbor depth $D\ge1$ and ring length $N\ge8D+10$, there are only finitely many distinct conserving circuit actions modulo phase for the uniform chain. For a fixed spatial period and depth the same finiteness holds for rules that reuse the same periodic gates on every sufficiently large compatible ring. We count distinct induced actions, not gate decompositions.
\end{prop}
\begin{proof}
Fix a matching architecture. A differentiable path of conserving gates gives $K(s)=\ii U'(s)U(s)^\dagger$, a sum of operators on intervals of at most $2D$ sites by differentiating one gate at a time and conjugating through the succeeding layers. Differentiation of $UHU^\dagger=H$ gives $[K,H]=0$. Chiba's periodic-chain result \cite[Theorems~1--2]{chiba} applies to \emph{sums}, including nonuniform densities, of this range on the uniform mixed-field ring. Since $2D<N/2$, it gives $K=a(s)H+b(s)\one$. Integration from $s_0$ yields $U(s)U(s_0)^\dagger=e^{-\ii f(s)H}$ up to phase, where $f(s_0)=0$ and $f'=a$. The left side has causal radius at most $2D$.

To see why $f$ cannot vary, set $r=2D+1$ and use the Pauli string $P_r=Y_0X_1\cdots X_{r-1}Z_r$. In the nested commutators $\operatorname{ad}_H^k(X_0)$, its coefficient first occurs at order $2r-1$, with value $2\ii J(-4Jg)^{r-1}$. Indeed to extend support to the right one first uses $JZ_0Z_1$, producing $2\ii JY_0Z_1$. Each extension thereafter requires turning the current endpoint $Z$ by $gX_j$ and then extending by $JZ_jZ_{j+1}$. The two commutators multiply the coefficient by $-4Jg$. Any earlier leftward move, field commuting with the leading $Z$, or action on the interior cannot effect the required extension at this order. Going the other way round the ring cannot reach site $r$ at these orders. Consequently the analytic coefficient in $e^{\ii tH}X_0e^{-\ii tH}$ begins at order $2r-1$ with nonzero coefficient
\[
 -\frac{2^{2r-1}J^r g^{r-1}}{(2r-1)!}.
\]
If $a$ were nonzero somewhere, choose $s_0$ there. Then $f(s)$ ranges over an interval around zero, incompatible with a radius-$2D$ action on that interval.

The gate tuples satisfying the unitary and conservation equations form a real semialgebraic set in their real and imaginary entries. It admits a finite decomposition into smooth cells; any two points of a cell can be joined by a piecewise differentiable path there \cite{bcr}. Each cell therefore has constant physical action, and the number of architectures for fixed $N,D$ is also finite. For a fixed period $p$, choose a compatible multiple of $p$ sufficiently long that local supports and all their translates in one period are distinguished without wraparound. Conservation of the formal sum implies conservation on this ring: each finite-span coefficient in a periodic translate orbit is the same local coefficient sum. Equality of actions on the ring conversely determines the action on single-site Pauli generators, since their light cones have fixed diameter. Thus the same finite bound applies to the periodic all-size actions.
\end{proof}
The set in Proposition~\ref{pr:finite} need not be closed under composition at the specified depth. Finiteness does not make every conserving action trivial. In particular this argument does not choose a local logarithm of an isolated circuit.

\paragraph{Where boundary propagation stops.}
On an open uniform chain with $Jg\ne0$, the unital complex associative algebra generated by $H,Z_1$ is the whole matrix algebra. The identity $[H,Z_1]=-2\ii g Y_1$ supplies $Y_1,X_1$; $[H,Y_1]$ supplies $X_1Z_2$ after subtraction of onsite terms, and multiplication gives $Z_2$. At successive interior sites subtract the known left neighbor as in Proposition~\ref{th:block}. On a ring the same induction starts with $H$ and \emph{two adjacent} physical $Z$'s. This is algebra generation, not a dynamical Lie-controllability claim. In the two-layer proof the intersection of two two-site blocks is a single physical qubit. If instead two larger blocks overlap on two sites, identification of one copy of the qubit algebra in the overlap does not identify that copy with a particular physical qubit or exhaust the overlap algebra. The endpoint recursion cannot be invoked without that additional alignment.

\section{Finite checks and limits}
For illustration, represent the local commutator on traceless Pauli strings and use the normalized Hilbert--Schmidt basis for its image. Figure~\ref{fig:finite} compares four interval lengths. At $(J,g,h)=(2,3,5)$ the smallest singular values are $2.67629$, $1.75970$, $0.91649$ and $0.45831$ for $L=1,2,3,4$, respectively.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/commutator_controls.pdf}
\caption{Finite checks, not an extrapolation in $L$. (A) Smallest singular values of the commutator on traceless interval operators at $J=2$, $g=3$, for two longitudinal fields. In each series the four integer matrices have full rank $3,15,63,255$ modulo $1\,000\,003$. (B) At $J=2$, $g=0$, $h=5$ the modular nullities are instead nonzero. Points show only the computed lengths.}
\label{fig:finite}
\end{figure}

Full modular rank of the integer coefficient matrix for $[H,\cdot]/(2\ii)$ certifies characteristic-zero full rank for these instances. The displayed singular values are for $[H,\cdot]$ itself, with the factor of two restored. They are floating-point estimates, not interval enclosures. The full ranks persist at $h=0$. Vanishing transverse field changes the situation: $Z$ dephasing is then a local nonunitary channel preserving every energy moment. When $J=0$, onsite dephasing in the field basis gives another such example. For homogeneous decoupled sites, alternating swaps can move the two sublattices in opposite directions while preserving the onsite energy sum.

For the six-site ring at $(J,g,h)=(2,3,5)$, apply a seeded two-site unitary, one-site amplitude damping ($p=0.31$), then a fixed two-branch channel. The control script specifies the gates and site indices (NumPy seed 531008). For $r=L=2$ it gives $\Gamma^2=0.35805$, a bound of $0.069295$ in Eq.~\eqref{eq:quant}, and an actual defect norm of $367.9723$. This tests the normalization, not sharpness or mean conservation. At the same couplings the first four propagation coefficients are $4\ii,-96\ii,2304\ii,-55296\ii$. Of the $2^5\,5!=3840$ signed coordinate permutations of five bits, ten conserve the diagonal energy at $(J,h)=(2,5)$ and ten at $(2,2)$. These finite controls do not replace the spatially inhomogeneous proof of Theorem~\ref{th:2}.

The main open distinction is between \emph{reversibility} and \emph{triviality}. The first follows at finite depth under two-moment conservation within \eqref{eq:range}. The second has been shown for the two staggered layers under a longitudinal pin, but not for arbitrary isolated, non-Clifford gates at larger depth. Conversely, conservation of the mean alone for several overlapping nonunital layers does not fall under the disjoint-block proof.

\clearpage
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 assisted with mathematical derivations, literature analysis, and manuscript preparation. Gemini 4 Neon reviewed the manuscript and its figures. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}